\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textnormal{doi:#1}}}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\soc}{soc}
\DeclareMathOperator{\hd}{hd}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Ext}{Ext}
\title[Heller shifts of source permutation modules]{Self-injectivity of Heller shifts in the Klein-four source models}
\hypersetup{pdftitle={Self-injectivity of Heller shifts in the Klein-four source models},pdfauthor={Y. T. Miah}}
\author{Y. T. Miah}
\date{24 December 2026}
\begin{document}
\begin{abstract}
For the three Klein-four source models in characteristic two,
we determine which Heller shifts of the source permutation module have
self-injective ordinary endomorphism algebra: only the unshifted module
does. Here a shift means its projective-free representative, and the
field is algebraically closed. Two models are instances of a result
valid in any positive characteristic: for a noncyclic abelian Sylow
$p$-subgroup $P$ in $P\rtimes E$, with $E$ a $p'$-group, the same
criterion holds for the inflated regular module $kE$, whether or not
$E$ acts faithfully. For the principal block of $kA_5$, the trivial
summand supplies the obstruction. Cohomology detects a nonsimple head
or socle in each of its nonzero shifts; a stable equivalence explains
why that obstructs self-injectivity of the ordinary endomorphism algebra
of the entire shifted module.
\end{abstract}
\maketitle
\section{Introduction}

A Heller shift does not change the stable endomorphism ring. It can
nevertheless destroy self-injectivity of the ordinary endomorphism
ring: the latter still contains the maps through projectives. For the
three source permutation modules of Klein-four type, Kessar and
Linckelmann determined the unshifted endomorphism algebras and
established failure of self-injectivity at the first positive shift
\cite[Theorem~1.10 and Remark~9.1]{KessarLinckelmann2025}.
Could a later shift restore self-injectivity? We show that it
cannot, in either direction.

The two arguments use different information discarded in the stable
category. In the normal-Sylow case we exhibit enough ordinary
endomorphisms in the socle of a local algebra. For the $A_5$ model,
where this algebra is not local, we instead test the head and socle
of one summand of the shifted module.

Throughout, $k$ is an algebraically closed field of characteristic
$p>0$, and modules are finite-dimensional left modules. For a
finite-dimensional algebra $A$, write $J(A)$ for its radical,
$\hd(V)=V/J(A)V$ for the head of an $A$-module $V$, and $\soc(V)$
for its socle. An algebra is called self-injective when its left
regular module is injective. For finite-dimensional algebras this is
equivalent to the corresponding right-module condition, so the property
is unchanged on passing to the opposite algebra.

For a self-injective algebra, $\Omega_A V$ is the kernel of a minimal
projective cover and $\Omega_A^{-1}V$ is the cokernel of a minimal
injective envelope. All Heller shifts below mean the representatives
with no nonzero projective summand. In particular, no additional
projective summands are included in the ordinary endomorphism algebra.

\begin{theorem}\label{thm:normal}
Let $P$ be a noncyclic finite abelian $p$-group, let $E$ be a finite
group of order prime to $p$ acting on $P$, and put $H=P\rtimes E$.
Inflate the regular $kE$-module along $H\to E$. Then, for every
$n\in\mathbb Z$,
\[
 \End_{kH}\bigl(\Omega_{kH}^{n}(kE)\bigr)
       \text{ is self-injective}\quad\Longleftrightarrow\quad n=0.
\]
The action of $E$ is allowed to have a kernel.
\end{theorem}

The local abelian obstruction behind this theorem is already recorded
by Kessar and Linckelmann \cite[Remark~10.3]{KessarLinckelmann2025}:
for a noncyclic finite abelian $p$-group, the trivial module is the only
endotrivial module with both simple head and simple socle. We give the
minimal-resolution calculation for the syzygies and show how the
obstruction passes to the semidirect product. The passage uses an
explicit skew group description of an induced endomorphism algebra.

Our second theorem concerns the three familiar Klein-four models.
Assume $p=2$, put $P=C_2\times C_2$, and identify $P$ with a Sylow
subgroup of $A_4$ and of $A_5$. Let $b_0$ be the principal block
idempotent of $kA_5$, and set
\begin{equation}\label{eq:three-models}
 A_1=kP,\qquad A_2=kA_4,\qquad A_3=kA_5b_0,
 \qquad U_j=A_j\otimes_{kP}k.
\end{equation}
The $kP$-action on a block algebra is the one induced by multiplication
by the elements of $P$ followed by its block idempotent.

\begin{theorem}\label{thm:models}
For the algebras and modules in \eqref{eq:three-models}, for every
$j\in\{1,2,3\}$ and every $n\in\mathbb Z$,
\[
 \End_{A_j}\bigl(\Omega_{A_j}^{n}U_j\bigr)
       \text{ is self-injective}\quad\Longleftrightarrow\quad n=0.
\]
\end{theorem}

The question in \cite[Remark~9.1]{KessarLinckelmann2025} also asks
for the ordinary endomorphism algebras themselves. Theorem~\ref{thm:models}
settles the self-injectivity part, not the full calculation at every shift.
For the first $A_5$-shift we obtain dimension $9$, correcting the
dimension $7$ in version~1 of that remark; this numerical correction
does not change its non-self-injectivity conclusion. The cases $j=1,2$
follow from Theorem~\ref{thm:normal}; the principal block of $A_5$
requires a different argument.

The three source-algebra models themselves are established by
Craven, Eaton, Kessar and Linckelmann
\cite[Theorem~1.1]{CravenEatonKessarLinckelmann2011}. Here the modules
in \eqref{eq:three-models} are specified from the outset. The result
does not supply a self-injectivity premise for source permutation
modules of arbitrary blocks. Consequently it yields no further block
classification or unrestricted source-algebra finiteness theorem.

Section~\ref{sec:normal} proves Theorem~\ref{thm:normal}.
Section~\ref{sec:support} records a stable support lemma and the
needed consequence of Green's theorem in the arbitrary-module form
presented by Geck \cite[\S2.C, Theorem~2.13]{Geck2001}. We include
the short proof of that consequence. Section~\ref{sec:models}
describes the exact $A_5$ module and its stable equivalence with
$kA_4$. Section~\ref{sec:shifts} computes enough cohomology to rule
out simple head and simple socle simultaneously for every nonzero
shift of the trivial $A_5$-module, completing the proof.

We write $V^*$ for the $k$-dual, with contragredient action for group
modules. Stable Hom spaces, denoted by $\underline{\Hom}$, are
ordinary Hom spaces modulo maps factoring through projective modules.
For a self-injective algebra, $\Omega$ is an autoequivalence of the
stable category. A projective-free indecomposable remains such under
its projective-free Heller shifts.

\section{The normal Sylow subgroup theorem}\label{sec:normal}

\subsection{A local socle obstruction}

Recall that a $kP$-module $V$ is endotrivial if
$V\otimes_k V^*\cong k\oplus Q$ for a projective $kP$-module $Q$.
Its stable endomorphism algebra is then $k$. In particular, this holds
for each projective-free syzygy of the trivial module. Indeed, tensoring
the defining exact sequence for $\Omega(k)$ with a module preserves
projectives and realizes its syzygy in the stable category. Tensoring
with $\Omega^n(k)$ is therefore stably inverse to tensoring with
$\Omega^{-n}(k)$. The trivial module is indecomposable and has stable
endomorphism algebra $k$ when $P\ne1$.

\begin{lemma}\label{lem:local-socle}
Let $P$ be a nontrivial finite $p$-group, put $R=kP$, and let $V$
be an indecomposable projective-free endotrivial $R$-module. Set
\[
 D=\End_R(V),\qquad h=\dim_k\hd(V),\qquad s=\dim_k\soc(V).
\]
The two-sided annihilator of $J(D)$ contains a subspace of dimension
$sh$. If $D$ is self-injective, then $s=h=1$.
\end{lemma}

\begin{proof}
The algebra $D$ is local. Its ideal of maps factoring through
projectives is proper and has quotient
$\underline{\End}_R(V)=k$, so this ideal is exactly $J(D)$.

Every map $V\to R$ has image in $J(R)$. Otherwise its image contains
a unit, so the map is surjective and splits, contrary to the absence
of projective summands in $V$. Every map $R\to V$ kills $\soc(R)$.
For this assertion, write
\[
 N_P=\sum_{g\in P}g,\qquad \soc(R)=kN_P.
\]
If $N_Pv\ne0$, then $r\mapsto rv$ embeds $R$ in $V$: every nonzero
left ideal of the local symmetric algebra $R$ meets its simple
essential socle, and hence cannot lie in this map's kernel. The
embedding splits because $R$ is injective, again giving a projective
summand of $V$.

A map through a projective is a sum of maps through $R$. For every
$f\in J(D)$ the preceding facts consequently give
\begin{equation}\label{eq:radical-action}
 f(V)\subseteq J(R)V,\qquad f(\soc(V))=0.
\end{equation}
For the second inclusion, a map $V\to R$ sends $\soc(V)$ into
$\soc(R)$ before the second map kills it.

Both $\hd(V)$ and $\soc(V)$ are direct sums of the trivial
$P$-module. Every $k$-linear map between them is therefore $R$-linear.
Composing such a map with the quotient from $V$ and the inclusion into
$V$ embeds
\[
 \Hom_k(\hd(V),\soc(V))\hookrightarrow D.
\]
By \eqref{eq:radical-action}, composition on either side with every
element of $J(D)$ is zero. This proves the asserted dimension bound.

A split local finite-dimensional self-injective algebra has
one-dimensional socle. Its regular module is an indecomposable
injective, hence the injective envelope of its unique simple module;
that simple module is one-dimensional over $k$. Thus self-injectivity
would imply $sh\le1$. Since $s,h$ are positive integers, both are one.
\end{proof}

\subsection{Minimal resolutions of abelian groups}

Write
\[
 P=C_{p^{a_1}}\times\cdots\times C_{p^{a_r}},\qquad r\ge2.
\]
For a cyclic factor, its group algebra is $k[x]/(x^{p^{a_i}})$,
where $x$ is a generator minus one. The minimal resolution of the
trivial module has one free generator in each degree, with alternating
differentials multiplication by $x$ and by $x^{p^{a_i}-1}$.
Tensor the $r$ resolutions over $k$ and take the total complex.
Exactness over the field gives a resolution of $k$ over $R=kP$.
Every differential has radical entries, so the resolution is minimal.
Its free rank in degree $j$ is the number of ordered $r$-tuples of
nonnegative integers with sum $j$, namely
\begin{equation}\label{eq:betti}
 \beta_j=\binom{j+r-1}{r-1}.
\end{equation}

For $V_n=\Omega_R^n(k)$ and $n\ge1$, the minimal projective cover
in degree $n$ gives
\begin{equation}\label{eq:head-socle}
 \dim_k\hd(V_n)=\beta_n,
 \qquad \dim_k\soc(V_n)=\beta_{n-1}.
\end{equation}
To see the second equality, regard $V_n$ as the kernel in the free
module of degree $n-1$. Radical entries kill that free module's
socle. For $n=1$, the augmentation also kills the socle, since
$|P|=0$ in $k$. Thus the whole ambient socle lies in $V_n$; the
socle of a submodule is its intersection with the ambient socle.
The free module has socle dimension $\beta_{n-1}$, as required.

The modules $V_n$ are indecomposable projective-free endotrivial
modules. Since $\beta_n\ge2$ and $\beta_{n-1}\ge1$,
Lemma~\ref{lem:local-socle} gives
\begin{equation}\label{eq:local-failure}
 \End_{kP}(\Omega_{kP}^n(k))
       \text{ is not self-injective}\qquad(n>0).
\end{equation}
The dual of $\Omega^n(k)$ is $\Omega^{-n}(k)$, so the same conclusion
holds for negative $n$. This explicit calculation is consistent with
the abelian endotrivial observation in
\cite[Remark~10.3]{KessarLinckelmann2025}.

For the Klein four group and $t=|n|>0$, the head and socle sizes
are $t+1,t$ for positive shifts and $t,t+1$ for negative shifts.
These sizes can also be read off the indecomposable module diagrams
of Chebolu--Min{\'a}{\v c} \cite[Lemma~2.6]{CheboluMinac}.
More precisely, Pforte and Murray give the ordinary endomorphism
ring of the direct sum of the two dual odd-dimensional modules
\cite[Lemmas~6.1--6.2]{PforteMurray}; either corner already gives
the corresponding Klein four endomorphism algebra.
At $n=1$ they yield two independent head-to-socle endomorphisms,
in agreement with the explicit dimension-three algebra in
\cite[Remark~9.1]{KessarLinckelmann2025}.

\subsection{Induction and injectivity descent}

\begin{proof}[Proof of Theorem~\ref{thm:normal}]
Put $A=kH$ and $R=kP$. Since $P$ is normal and $|E|$ is prime to
$p$, the ideal $J(R)A$ is nilpotent and its quotient is the semisimple
algebra $kE$. Hence
\begin{equation}\label{eq:radical-equality}
 J(A)=J(R)A.
\end{equation}

First let $n>0$. Restrict a minimal $A$-projective resolution of $k$
to $R$. Its projective terms become free $R$-modules, and
\eqref{eq:radical-equality} says that each differential still has
image in the radical of its target. The restricted resolution is
therefore minimal. Thus
\[
 V=\Omega_A^n(k)\quad\text{satisfies}\quad
 \Res_P^H V\cong\Omega_R^n(k)
\]
as actual modules, with no extra projective summand. Conversely,
inducing the minimal $R$-resolution of $k$ to $H$ remains minimal,
again by \eqref{eq:radical-equality}. Since
$\Ind_P^H(k)\cong kE$, it follows that
\begin{equation}\label{eq:induced-shift}
 M_n=\Omega_A^n(kE)\cong\Ind_P^H(\Res_P^H V).
\end{equation}

Let $D=\End_R(V)$ and $T=\End_A(M_n)$. We describe the relation
between these algebras explicitly. As $V$ extends to $H$, the induced
module in \eqref{eq:induced-shift} can be written as $V\otimes_k kE$,
where $P$ acts on the first factor and $E$ acts diagonally on $V$ and
by left translation on the second factor. For $a\in D$, define an
operator on the component indexed by $e\in E$ by
\[
 v\otimes e\longmapsto(eae^{-1})(v)\otimes e.
\]
It commutes with $H$ and embeds $D$ in $T$. Right translations of
the $kE$ factor also commute with $H$. They normalize this embedded
copy of $D$ and give the usual skew group algebra description, with
the opposite-group convention if right translations are indexed by
their multipliers.

Here only two consequences of that description are needed. The
operators obtained from a basis of $D$ followed by the $|E|$ right
translations are linearly independent: evaluate a linear relation on
the component indexed by the identity, and separate the resulting
components. Frobenius reciprocity gives
\[
 \dim_k T
 =\dim_k\Hom_R\bigl(V,\Res_P^H\Ind_P^H V\bigr)
 =|E|\dim_k D,
\]
because each conjugate of $V$ is isomorphic to $V$. The operators
therefore span $T$. Since the translations normalize $D$, they form
a basis over $D$ on either side. In particular, $T$ is free as both
a left and a right $D$-module, and $D$ is a direct summand of the
left $D$-module $T$.

If $T$ were self-injective, its restriction to $D$ would be injective.
Indeed, the induction functor $T\otimes_D-$ is exact by right
$D$-freeness, and the adjunction
\[
 \Hom_D(-,\Res_D^T T)
       \cong\Hom_T(T\otimes_D-,T)
\]
shows that the contravariant functor on the left is exact.
The direct summand $D$ would then be injective as a left $D$-module.
This contradicts \eqref{eq:local-failure}. Thus $T$ is not
self-injective for $n>0$.

The inflated regular module $kE$ is self-dual. Duality of minimal
resolutions gives $M_n^*\cong M_{-n}$, and duality identifies their
endomorphism algebras as opposite algebras. This proves the negative
case. Finally, at $n=0$ the endomorphism algebra is $kE^{\mathrm{op}}$,
which is semisimple by Maschke's theorem. The action of $E$ was never
required to be faithful.
\end{proof}

\section{Stable support and simple ends}\label{sec:support}

The simple-target comparison used below also appears in
Chen--Xing--Zhang \cite[Lemma~2.1]{CXZ2026}; for a self-injective
algebra its dual gives the simple-source comparison. Their criteria
for simple-minded systems concern stable morphisms. Here the
endomorphism algebra whose self-injectivity is at issue is the
ordinary one.

The property we transport is not self-injectivity. It is the presence
of each simple type at both ends of a module. For a projective-free
module, nonzero maps to or from a simple remain nonzero on passage to
the stable category; this lets us recover ordinary head and socle
support on the other side of the equivalence.

\begin{lemma}\label{lem:stable-support}
Let $C,D$ be indecomposable nonsemisimple self-injective split
finite-dimensional algebras, and let their stable module categories
be equivalent. Let $V$ be a semisimple $D$-module containing every
simple $D$-module, and let $M$ be the projective-free representative
of its image. Every simple $C$-module occurs in both $\hd(M)$ and
$\soc(M)$.
\end{lemma}

\begin{proof}
We first check two elementary facts about maps through projectives.
If $Y$ has no projective summand and $S$ is simple, a map
$Y\to S$ factoring through a projective is zero. Decompose the
intermediate projective into indecomposable summands $Q$. A map
$Y\to Q$ cannot be surjective, since a surjection would split.
Its image therefore lies in the unique maximal submodule of $Q$,
which every map $Q\to S$ kills.

Dually, a map $S\to Y$ factoring through a projective is zero.
If the resulting composite through an indecomposable projective
$Q$ were nonzero, the map $Q\to Y$ would be nonzero on the simple
essential socle of $Q$. Its kernel would then be zero. As $Q$ is
injective, this would split an embedding of $Q$ into $Y$, again a
contradiction.

Let $S$ be a simple $C$-module. An indecomposable nonsemisimple
self-injective algebra has no projective simple module, so $S$ is
nonzero in the stable category. Choose a nonzero projective-free
representative $Y$ of its inverse image. The module $Y$ has a simple
quotient and a simple submodule. Both simple types occur as direct
summands of $V$, and the preceding facts show that the corresponding
maps give
\[
 \underline{\Hom}_D(Y,V)\ne0,
 \qquad \underline{\Hom}_D(V,Y)\ne0.
\]
The stable equivalence transports these spaces to nonzero stable Hom
spaces between $S$ and $M$ in both directions. Thus there are actual
nonzero maps $S\to M$ and $M\to S$. These exhibit $S$ in the socle
and head, respectively.
\end{proof}

We use the following consequence of the Green--Cabanes--Linckelmann
theorem, in the form of \cite[Theorem~2.13]{Geck2001}. Green's
original theorem \cite{Green1978} treats an induced trivial module.
For a broader analysis of the socle under the same equality of simple
supports, see Hiss, K\"onig and Naehrig
\cite[Hypothesis~1.1 and Theorem~1.2]{HKN2012}. We need only the
following necessary condition, so we give its short proof.

\begin{lemma}\label{lem:simple-ends}
Let $C$ be a finite-dimensional split algebra and $M$ a finite-dimensional
$C$-module. Suppose the simple types in $\hd(M)$ and $\soc(M)$ are
the same, without any requirement on their multiplicities. If
$\End_C(M)$ is self-injective, then every indecomposable direct
summand of $M$ has simple head and simple socle.
\end{lemma}

\begin{proof}
Put $T=\End_C(M)^{\mathrm{op}}$, and let $I$ be an indecomposable
summand of $M$. The module $\Hom_C(M,I)$ is an indecomposable
projective left $T$-module, as follows either from the projection
idempotent onto $I$ or from the usual equivalence between direct
summands of finite sums of $M$ and projective $T$-modules. Since
$T$ is self-injective, this module has simple essential socle.

If $\soc(I)$ were not simple, it would contain two simple submodules
$S,S'$ with zero intersection. Each occurs in $\soc(M)$, and hence
also in $\hd(M)$ by hypothesis. Therefore $\Hom_C(M,S)$ and
$\Hom_C(M,S')$ are nonzero. Composition with the inclusions into
$I$ identifies them with submodules of $\Hom_C(M,I)$ having zero
intersection. This contradicts the essential simple socle. Thus
$\soc(I)$ is simple.

Apply the same argument to the dual right $C$-module $M^*$. Its head
and socle have the same simple support, and its endomorphism algebra
is the opposite of $\End_C(M)$, hence is self-injective. The socle
of $I^*$ is simple, so the head of $I$ is simple as well.
\end{proof}

\section{The principal block of \texorpdfstring{$A_5$}{A5} and its module}\label{sec:models}

In this section $p=2$. Put $G=A_5\cong\mathrm{SL}_2(\mathbb F_4)$,
let $N=A_4$ be a point stabilizer in the action on
$\mathbb P^1(\mathbb F_4)$, and let $P$ be its normal Klein four
subgroup. Thus $N=P\rtimes C_3$. Two identifications are needed, one ordinary and one stable. First we
determine the actual summands of $U_3$; a projective summand could not
be ignored in a calculation of ordinary endomorphisms. We then show
that $U_3$ corresponds stably to the sum of the three simple
$kN$-modules. The first calculation also recovers the shift-zero result in \cite[\S9]{KessarLinckelmann2025}.

\subsection{The simple modules and the induced lines}

The five-point permutation module splits as
\begin{equation}\label{eq:five-points}
 k[G/N]=k\oplus Q,
\end{equation}
where $Q$ is the augmentation submodule. The constant vector has
augmentation $5=1$ in $k$, so the splitting is valid. On restriction
to $P$, one point is fixed and the other four form a regular orbit.
Projection onto the four moving coordinates identifies $Q|_P$ with
the regular $kP$-module. Hence $Q$ is projective, by detection of
projectivity on a Sylow subgroup.

The action of $G$ on the five points is doubly transitive. A
permutation-module endomorphism is determined by entries constant
on orbits of ordered pairs, so
$\dim_k\End_G(k[G/N])=2$. The invariant vectors form the constant
line, and $Q$ is its orthogonal complement for the permutation
pairing. Thus $Q$ is self-dual and has neither a trivial quotient nor
a trivial submodule. Equation~\eqref{eq:five-points} now gives
$\End_G(Q)=k$. In particular, $Q$ is indecomposable. It is in fact
simple: a nonsimple indecomposable projective over the symmetric
algebra $kG$ has isomorphic simple head and socle, and their
quotient--inclusion composite is a nonzero nonscalar endomorphism.
This would contradict $\End_G(Q)=k$. Thus $Q$ is a simple
projective module, belonging to a defect-zero block.

Let $S$ be the natural two-dimensional module for
$\mathrm{SL}_2(\mathbb F_4)$ and let $T$ be its field twist.
Both are irreducible: the upper and lower nontrivial unipotents
have different unique invariant lines. They are not isomorphic.
Indeed, if $\zeta$ is an eigenvalue of an element of order five,
the trace $t=\zeta+\zeta^{-1}$ satisfies $t^2+t+1=0$, so its
square differs from it. The field twist changes that trace to $t^2$.
Both modules are self-dual, by the determinant-one alternating form.

The four $2$-regular conjugacy classes of $A_5$ are the identity,
the class of $3$-cycles and the two classes of $5$-cycles. The
Brauer count of simple modules therefore shows that
\begin{equation}\label{eq:simple-list}
 k,\ S,\ T,\ Q
\end{equation}
is the full list of simple $kG$-modules.

Write $1,\chi,\chi^{-1}$ for the three simple $kN$-modules, inflated
from $N/P=C_3$. Choose the nontrivial character so that, on the
diagonal torus, the natural module has socle character $\chi$.
The upper-triangular matrices in $N$ then give
\begin{equation}\label{eq:restricted-ends}
 \soc(S|_N)=\chi,\quad \hd(S|_N)=\chi^{-1},\qquad
 \soc(T|_N)=\chi^{-1},\quad \hd(T|_N)=\chi.
\end{equation}
These restrictions have length two and are nonsplit, as the
unipotent subgroup acts nontrivially.

Projection onto the affine four-point orbit in
\eqref{eq:five-points} is also $N$-equivariant. It identifies $Q|_N$
with the affine permutation module, whose restriction to $P$ is
regular. Its head and socle are both the trivial $N$-module: the
coinvariant line and the norm line of $kP$ are fixed by $C_3$.
For later use, $kN$ is indecomposable. One can see this directly in
this projective cover of the trivial module. The radical equality
$J(kN)=J(kP)kN$ identifies its middle radical layer with
$J(kP)/J(kP)^2$. The order-three action has eigencharacters
$\chi,\chi^{-1}$ there. All three simple types consequently occur
in the same indecomposable projective, so they lie in one block.

Set $X=\Ind_N^G\chi$. Frobenius reciprocity, using
\eqref{eq:simple-list} and \eqref{eq:restricted-ends}, gives
\[
 \hd(X)=S.
\]
The multiplicity is one. There are no contributions from $k$ or
$Q$, since the head and socle of their restrictions to $N$ have no
nontrivial quotient character. Induction is also coinduction for
finite groups, so the other adjunction gives
\[
 \soc(X)=T.
\]
The module $X$ has dimension five. Its simple head makes it
indecomposable, and the two end factors account for four dimensions.
The remaining one-dimensional factor is $k$. Thus $X$ is uniserial,
with successive factors from head to socle
\begin{equation}\label{eq:X-factors}
 X:\ S,\ k,\ T.
\end{equation}
For clarity, simple head and simple socle force this length-three
module to be uniserial: its unique maximal submodule has length two
and its simple socle is essential, so that submodule is nonsplit.
All three factors in \eqref{eq:X-factors} belong to one block, which
is therefore the principal block. Similarly,
\begin{equation}\label{eq:Xdual-factors}
 \Ind_N^G\chi^{-1}\cong X^*:\ T,\ k,\ S.
\end{equation}
The principal block has exactly the three simple modules $k,S,T$;
the remaining simple $Q$ is projective.

Induction in stages and \eqref{eq:five-points} now give the exact
module decomposition
\begin{equation}\label{eq:U-decomposition}
 U_3=b_0\Ind_P^G k
   \cong b_0\Ind_N^G(1\oplus\chi\oplus\chi^{-1})
   \cong k\oplus X\oplus X^*.
\end{equation}
In particular, $\dim_k U_3=11$. These summands are projective-free:
they are indecomposable and their dimensions $1,5,5$ are not
divisible by $|P|=4$.

\subsection{The endomorphism algebra at shift zero}

The distinct factors in \eqref{eq:X-factors} imply
$\End_G(X)=k$. More explicitly, an endomorphism acting trivially
on the simple head has image in $\rad(X)$, which has no composition
factor of type $S$; a nonzero quotient of $X$ has head $S$,
so such an endomorphism is zero. The same argument applies to $X^*$.
There are no maps in either direction between $k$ and $X$ or $X^*$.

Every nonzero map $X\to X^*$ has image $S=\soc(X^*)$ and factors
through $\hd(X)=S$. Indeed, a larger image in the uniserial module
$X^*$ would have head $k$ or $T$, whereas a nonzero quotient of
$X$ has head $S$. Thus $\Hom_G(X,X^*)$ is one-dimensional.
The reverse Hom space is also one-dimensional, with image $T$.
Both composites are zero, since each head-to-socle map kills the
socle of its source.

Consequently
\begin{equation}\label{eq:zero-endomorphisms}
 \End_{A_3}(U_3)\cong k\times R_2,
\end{equation}
where $R_2$ is the four-dimensional algebra of the oriented two-cycle
with both paths of length two zero. It is self-injective. For
example, the linear functional on $R_2$ taking each arrow to one
and both primitive idempotents to zero has a nondegenerate product
pairing, so $R_2$ is a Frobenius algebra. The other two models give
\[
 \begin{aligned}
 U_1&=k,&\qquad \End_{A_1}(U_1)&=k,\\
 U_2&=kC_3=1\oplus\chi\oplus\chi^{-1},&
 \End_{A_2}(U_2)&=k^3.
 \end{aligned}
\]
This proves the shift-zero assertion for all three models.

\subsection{The stable equivalence}

There are two $N$-double cosets in $G$. The intersection
$N\cap gNg^{-1}$ for a representative of the nonidentity double
coset is a group of order three. Mackey's formula therefore gives,
for every $kN$-module $V$,
\[
 \Res_N^G\Ind_N^G V\cong V\oplus Q_V,
\]
where $Q_V$ is projective: the other summand is induced from a module
for a group of odd order, whose group algebra is semisimple.

For every $kG$-module $W$, the tensor identity and
\eqref{eq:five-points} give
\[
 \Ind_N^G\Res_N^G W
       \cong W\otimes_k k[G/N]
       \cong W\oplus(W\otimes_k Q).
\]
The second summand is projective. Tensoring a group module with a
free group module, using the diagonal action, is free; the assertion
for a projective summand follows at once. These two identities prove
that induction and restriction induce inverse stable equivalences.
This trivial-intersection equivalence for $A_4$ and $A_5$
is also used by Carlson, Mazza and Nakano
\cite[proof of Theorem~4.2, p.~53]{CarlsonMazzaNakano} to identify
the groups of endotrivial modules. The induction calculation above
keeps track of ordinary projective summands as well.
The block containing $Q$ is a matrix algebra, so discarding it does
not change the stable category. We obtain a stable equivalence between
$kN$ and $A_3=kGb_0$ which takes the sum of all three simple
$kN$-modules to the projective-free module $U_3$ of
\eqref{eq:U-decomposition}.

\section{Cohomology and all integer shifts}\label{sec:shifts}

Continue with $G=A_5$, $N=A_4$ and characteristic two. The trivial
summand in \eqref{eq:U-decomposition} will obstruct self-injectivity
after every nonzero shift. We first check that its shifts cannot have
both simple head and simple socle.

\begin{proposition}\label{prop:trivial-shifts}
For every nonzero integer $m$, the projective-free module
$L_m=\Omega_{kG}^{m}(k)$ does not have both simple head and simple
socle.
\end{proposition}

\begin{proof}
Put $h_m=\dim_k H^m(G,k)$. In positive degrees, the two-double-coset
Mackey formula used in Section~\ref{sec:models} gives
\[
 \operatorname{res}_N^G\operatorname{cor}_N^G=1
       \quad\text{on }H^m(N,k).
\]
The other double-coset term factors through the positive-degree
cohomology of $C_3$, which is zero in characteristic two. The other
composite, transfer after restriction, is multiplication by
$[G:N]=5=1$ in $k$. Restriction therefore gives an isomorphism
$H^m(G,k)\cong H^m(N,k)$ for $m>0$.

Since $N=P\rtimes C_3$ and taking $C_3$-invariants is exact,
\[
 H^*(N,k)\cong H^*(P,k)^{C_3}.
\]
For $P=C_2\times C_2$ in characteristic two the standard cyclic
resolutions and their tensor product give
\[
 H^*(P,k)=k[x,y],\qquad \deg x=\deg y=1.
\]
The order-three action on degree one has eigenvalues $\omega,\omega^2$
for a primitive cube root $\omega\in k$. Choose $x,y$ to be
eigenvectors. The monomial $x^a y^{m-a}$ is invariant precisely when
$a+2(m-a)$ is divisible by three. Thus, also including degree zero,
\begin{equation}\label{eq:cohomology-count}
 h_m=\#\{a\in\mathbb Z:0\le a\le m,\ a\equiv2m\pmod3\}.
\end{equation}
In degrees $0,1,\ldots,6$ the dimensions are
\begin{equation}\label{eq:low-cohomology}
 1,\ 0,\ 1,\ 2,\ 1,\ 2,\ 3.
\end{equation}
In fact $h_{m+3}=h_m+1$: the required residue class is unchanged,
and the three new candidates $m+1,m+2,m+3$ contribute exactly one
solution. In particular $h_m\ge2$ for every $m\ge5$. This leaves
degrees $1,2,4$, in which counting trivial quotients alone will not
detect a nonsimple head.

For $m\ge1$, minimality of the projective resolution gives
\begin{equation}\label{eq:trivial-head-multiplicity}
 [\hd(L_m):k]=h_m.
\end{equation}
Indeed, applying $\Hom_{kG}(-,k)$ to a minimal projective resolution
makes every differential zero, and the projective cover of $L_m$
has the same head as $L_m$.

We also need the relation
\begin{equation}\label{eq:preceding-socle}
 \soc(L_m)\cong\hd(L_{m-1})\qquad(m\ge2).
\end{equation}
To justify it, a component of a minimal differential between
indecomposable projective-injective modules kills the socle of its
source. Otherwise the component is injective on its simple essential
socle, hence injective, and it splits because its source is injective.
Its image would be an indecomposable projective direct summand of
the target, forcing that component to be an isomorphism. This is
impossible in a minimal differential. Therefore the full socle of
the projective module of degree $m-1$ lies in its kernel $L_m$.
The socle of the kernel equals this ambient socle. Symmetry of the
group algebra identifies the socle of a projective cover with its
head, proving \eqref{eq:preceding-socle}.

It remains to inspect the few small degrees not already covered by
\eqref{eq:trivial-head-multiplicity}. The field automorphism of
$\mathbb F_4$ interchanges the simple modules $S,T$ of
\eqref{eq:simple-list} and fixes $k$. Twisting a minimal projective
cover of $k$ by this automorphism gives another such cover. Hence
it fixes the isomorphism class of $L_1$. The module $L_1$ belongs
to the principal block, so its head has only the simple types $k,S,T$.
By $h_1=0$, the type $k$ is absent. The multiplicities of $S$ and
$T$ are equal and cannot both vanish. Thus $\hd(L_1)$ is not
simple. Equation~\eqref{eq:preceding-socle} then shows that
$\soc(L_2)$ is not simple.

For $m=3$ and every $m\ge5$, the head contains at least two copies
of $k$ by \eqref{eq:cohomology-count}. For $m=4$, its socle is the
head of $L_3$, again not simple. This covers every positive integer.
Finally, $L_{-m}\cong L_m^*$, which interchanges head and socle,
and proves the assertion for negative integers.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:models}]
For $A_1=kP$ and $A_2=k(P\rtimes C_3)$, the assertion is
Theorem~\ref{thm:normal}, since their specified modules are the
inflated regular modules of the respective quotients. The shift-zero
case for $A_3$ was proved in \eqref{eq:zero-endomorphisms}.

Let $n>0$. Compose the stable equivalence in
Section~\ref{sec:models} with $\Omega_{A_3}^n$. It takes the sum
of all simple $kN$-modules to the projective-free representative
$\Omega_{A_3}^n U_3$. Both algebras are indecomposable,
nonsemisimple and symmetric. Lemma~\ref{lem:stable-support} therefore
shows that every principal-block simple occurs in both the head and
the socle of this representative.

If its ordinary endomorphism algebra were self-injective,
Lemma~\ref{lem:simple-ends} would give simple head and simple socle
for every indecomposable summand. But \eqref{eq:U-decomposition}
shows that $\Omega_{A_3}^n(k)=L_n$ is one of those summands.
It remains indecomposable because $\Omega$ is a stable
autoequivalence and we have chosen projective-free representatives.
This contradicts Proposition~\ref{prop:trivial-shifts}.

For $n<0$, use $U_3^*\cong U_3$, evident from
\eqref{eq:U-decomposition}, and
$(\Omega_{A_3}^{n}U_3)^*\cong\Omega_{A_3}^{-n}U_3$.
The two ordinary endomorphism algebras are opposite, so their
self-injectivity is equivalent. The positive case proves the result.
\end{proof}

For clarity, in the first $A_5$-shift the ordinary endomorphism
algebra has dimension $9$ rather than the $7$ stated in version~1
of \cite[Remark~9.1, p.~32]{KessarLinckelmann2025}: the head
$S\oplus T$ of $\Omega(k)$ also maps onto the respective simple
socles of the two other summands. One can check the total without
counting arrows. If $P_0\twoheadrightarrow U_3$ is its minimal
projective cover, the long exact Hom sequences for its kernel give
\[
 \begin{aligned}
 \dim\End(\Omega U_3)
 &=\dim\End(U_3)+\dim\End(P_0)\\
 &\quad-\dim\Hom(P_0,U_3)-\dim\Hom(U_3,P_0).
 \end{aligned}
\]
Indeed, put $M=U_3$ and $L=\Omega M$. Applying $\Hom(-,M)$
and $\Hom(L,-)$ to $0\to L\to P_0\to M\to0$ leaves the two
error terms $\Ext^1(M,M)$ and $\Ext^1(L,L)$; they cancel because
syzygy is an autoequivalence of the stable category.
Injectivity of $P_0$ also gives
$\dim\Hom(L,P_0)=\dim\End(P_0)-\dim\Hom(M,P_0)$.
This explains why the displayed identity concerns ordinary
endomorphisms despite the use of a stable equivalence.

Here $P_0$ contains each principal-block projective once. Their
Cartan columns in the cited diagrams sum to $(8,5,5)$, while
$U_3$ has composition vector $(3,2,2)$ in simple order $(k,S,T)$.
The formula therefore gives $5+18-7-7=9$. More precisely, apply
the same identity to each ordered pair of summands. In order
$(k,X,X^*)$ the projective covers are of types $(k,S,T)$, and the
resulting matrix of Hom dimensions at shift one is
\[
 \begin{pmatrix}3&1&1\\1&1&0\\1&0&1\end{pmatrix}.
\]
For instance the $(k,X)$ entry is $0+2-1-0=1$. This locates
the two maps out of $\Omega(k)$ separately and does not change
the non-self-injectivity conclusion.

The conclusion concerns one common integer shift of each specified
module. The proof uses only the failure of self-injectivity and does
not compute a presentation of the endomorphism algebra at every
shift. In the source-permutation question of
\cite[Remark~9.1]{KessarLinckelmann2025}, applying this obstruction
to an unknown block would still require a separate theorem ensuring
the relevant endomorphism algebra is self-injective.

\section*{Use of AI}
This manuscript is primarily AI-generated, arising from mathematical
research investigations directed by the author. OpenAI's GPT-6 Pro was
used in earlier manuscript preparation, and GPT-6.2 Astra was used in
further literature review and revision.
\enlargethispage{2\baselineskip}
\bibliographystyle{amsplain}
\bibliography{references}
\end{document}